\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{19,64,104}
\definecolor{sea}{RGB}{0,102,100}
\definecolor{rust}{RGB}{160,57,22}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Quadratic vertex cut sparsifiers in directed graphs},
  pdfauthor={Javier Capello},
  pdfsubject={Directed vertex cuts. Preprint v1. AI-developed mathematics and Lean proofs.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\st}{\setminus}
\newcommand{\reach}{\rightsquigarrow}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\w}{\mathcal W}
\newcommand{\bb}{\mathcal B}
\title{\vspace{-2.0em}Quadratic vertex cut sparsifiers\\in directed graphs}
\author{Javier Capello\\\small Project lead and corresponding editor}
\date{\small 27 December 2026 \enspace$\cdot$\enspace Preprint v1
\enspace$\cdot$\enspace Not peer reviewed\\[.45em]
AI agents developed the mathematics, wrote the Lean proofs and programs,\\
and drafted this manuscript under the author's direction.}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
In every finite digraph with $k\ge 2$ terminals, a directed torso
on at most $k(k-1)$ vertices preserves the minimum vertex cut value
between every two subsets of terminals. Terminals may be deleted.
This answers the existence question of He, Li and Wahlstr\"om for
general digraphs. We obtain an exact bound for the stronger requirement
of retaining the original minimum cuts closest to the targets.
For source and target sets $S,T$, let $d_a$ count the targets other
than $a$ reachable from $a$. With this reachability relation fixed,
the largest possible number of nonterminals needed is
$\sum_{a\in S}\max\{d_a-1,0\}$.
For each vertex counted we construct a product of two vectors.
A scaling argument makes the products independent even in the
presence of directed cycles. For cut values alone, we give examples on $2m$
terminals requiring $m^2+m$ vertices. We formalize the proofs in Lean.
\end{abstract}

\section{The directed sparsifier theorem}\label{sec:result}

Let $G=(V,E)$ be a finite unweighted digraph. For $A,B\subseteq V$,
an \emph{$A$--$B$ cut} is a set $D\subseteq V$ for which no vertex
of $A\st D$ reaches a vertex of $B\st D$ in $G-D$. Write
$\lambda_G(A,B)$ for its minimum size. We use directed walks,
equivalently paths by removing repetitions. Every surviving vertex reaches
itself in zero steps. Thus every cut contains $A\cap B$, and deleting
all of $A$ always suffices. Loops cause no difficulty.

Fix two populations $S,T\subseteq V$, with $Y=S\cup T$ and $k=|Y|$.
A request consists of any $A\subseteq S$ and $B\subseteq T$.
A \emph{vertex cut sparsifier} is a directed unweighted graph containing
the labels $Y$ with the same $\lambda(A,B)$ for all requests.
Its size here is its number of vertices.

\begin{theorem}[Directed vertex cut sparsifiers]\label{thm:main}
For $k\ge 2$ there is one set $Y\subseteq X\subseteq V$ with
$|X|\le k(k-1)$ such that $X$ contains a minimum cut for every request.
The directed torso on $X$ is a vertex cut sparsifier.
For $k\le 1$ the terminals alone suffice.
\end{theorem}

The \emph{directed torso} $\Tor_G(X)$ has vertex set $X$. There is an
arc from $u$ to $v$ for $u\ne v$ if a directed walk from $u$ to $v$
has all internal vertices outside $X$. Torso arcs can be shortcuts.
We give no guarantee on their number beyond the bound for a simple
digraph, and make no efficiency claim for finding $X$.

There is a reason to be selective about minimum cuts. On a long
directed path between two terminals every vertex is a minimum cut
by itself. The union of \emph{all} minimum cuts can therefore have
arbitrary size, even though a single well-chosen cut suffices.

\newpage
\subsection{An exact bound for retaining closest cuts}

A minimum $A$--$B$ cut $D$ is \emph{closest to $B$} if $D$ itself is
the unique minimum $D$--$B$ cut. Section~\ref{sec:separate} proves that
such a cut exists and is unique. Denote it by $D_G(A,B)$. The choice
matters even on $a\to x\to b_1$, $x\to b_2$. For $\{a\}$ to
$\{b_1,b_2\}$ either $a$ or $x$ alone is optimal. Only $x$ is closest
to the targets. The two arcs from $x$ to the targets admit no other singleton cut.

Write $a\reach b$ for reachability in $G$ before any deletions. Define
\begin{equation}\label{eq:budget}
 T_a=\{b\in T:a\reach b\},\qquad
 d_a=|T_a\st\{a\}|,\qquad
 \bb_G(S,T)=\sum_{a\in S}(d_a-1)_+ ,
\end{equation}
where $z_+=\max\{z,0\}$. A source with at most one other reachable
target contributes zero. Let
\[
 Z=\bigcup_{A\subseteq S,\, B\subseteq T}\bigl(D_G(A,B)\st T\bigr).
\]
This set counts source vertices outside $T$ as well as nonterminals.

\begin{theorem}[Closest cuts at fixed reachability]\label{thm:exact}
For every finite digraph and every $S,T$,
\[
 |Z|\le \bb_G(S,T).
\]
The torso $H=\Tor_G(Y\cup Z)$ satisfies, simultaneously for all requests,
\[
 \lambda_H(A,B)=\lambda_G(A,B),\qquad D_H(A,B)=D_G(A,B).
\]
For any realizable reachability relation on $S\times T$, some digraph
with that same relation has $|Z\st S|=\bb_G(S,T)$. It may be chosen
acyclic when $S\cap T=\varnothing$.
\end{theorem}

Consequently $\bb_G(S,T)$ is the exact worst-case number of vertices
\emph{in addition to the terminals} needed to retain these closest cuts
at fixed source-to-target reachability. If only the populations are
fixed, the corresponding maximum is
\begin{equation}\label{eq:uniform}
 \sum_{a\in S} (|T\st\{a\}|-1)_+
 =
 \begin{cases}
  s(t-1)-|S\cap T|,&t\ge 2,\\
  0,&t\le 1,
 \end{cases}
 \qquad s=|S|,\quad t=|T|.
\end{equation}
Indeed the complete relation is realizable. Each summand is at most
$(k-2)_+$, proving Theorem~\ref{thm:main} from
Theorem~\ref{thm:exact}. Equality in the closest-cut bound $k(k-1)$
is possible when $S=T=Y$ and $k\ge 2$.

Reversing the arcs and swapping $A,B$ preserves the family of minimum
cuts. For values alone, we may therefore choose either orientation
and obtain the vertex bound
\begin{equation}\label{eq:reverse}
 k+\min\{\bb_G(S,T),\bb_{G^{\rev}}(T,S)\}
\end{equation}
by taking the torso in the original direction.
Section~\ref{sec:lower} gives lower bounds for arbitrary outputs.

\subsection{Prior work and the proof idea}

Kratsch and Wahlstr\"om~\cite[Theorem~1]{kw} give a randomized
polynomial-time construction of a set of size
$O(st\,\lambda_G(S,T))$ containing a minimum cut for every request.
Their path convention includes common endpoints
\cite[Proposition~1]{kw}. Koana and Kumabe~\cite[Theorem~1.2]{kk}
give a deterministic polynomial-time cubic bound for disjoint populations.
For directed acyclic graphs, He, Li and Wahlstr\"om~\cite[Theorem~19]{hlw}
obtain a quadratic cover of closest minimum cuts. They ask in
\cite[\S5]{hlw} whether quadratic-size sparsifiers exist for general
digraphs. Theorem~\ref{thm:main} answers this question in the model
of \cite[Definitions 3--4]{hlw}.

\newpage
For quasi-bipartite directed graphs, Boneh and Krauthgamer
\cite[Theorems 1.1--1.2]{bk} obtain quadratic bounds even on the
number of edges, with extensions when the components off the
terminals are small. Anand, Lee, Li and Saranurak
\cite[Theorem~9]{alls} address important separators for terminal
partitions up to a prescribed cut threshold.

The algebraic approach has precedents in the representative sets of
\cite{kw}, the paired gammoid construction of \cite{hlw}, and the
matrix methods of \cite[\S3]{kk}. In a cyclic graph there is no
topological ordering in which to process the vertices. Instead,
for a separator vertex $x$ we multiply two vectors entry by entry.
One vanishes on the source side of its separation. We can therefore
let the other grow there while making it uniformly small on the
target side. The product is nearly a coordinate vector at $x$.
A common linear relation saves one dimension for each source
that reaches at least one target, even when the sets of reachable
targets are disjoint.

\section{Closest separations and two matchings}\label{sec:separate}

A separation for $A,B$ has disjoint \emph{strict sides} $P,Q$.
Write $D=V\st(P\cup Q)$. We require
\begin{equation}\label{eq:valid}
  P\cap B=Q\cap A=\varnothing,\qquad
  \text{no arc goes from $P$ to $Q$}.
\end{equation}
A surviving walk starting in $A$ stays in $P$, so $D$ is a cut.
Conversely, given a cut $D$, let $Q$ consist of survivors that can
reach $B\st D$ in $G-D$ and put $P=V\st(D\cup Q)$.
This satisfies~\eqref{eq:valid}. Indeed an arc from $P$ into $Q$
would give its tail a walk to a surviving target. This $Q$ is
contained in the target side of every separation with separator $D$.

Call a separation \emph{optimal} if it maximizes $|P|+|Q|$, or
equivalently minimizes $|D|$. Among the optimal separations choose
one with smallest $|Q|$. Finiteness gives both optima.

\begin{lemma}[Extremal sides]\label{lem:extreme}
The chosen separation has $L\subseteq P$ and $Q\subseteq R$ for every
optimal separation $(L,R)$. It is unique, its target side is the set
of survivors reaching $B$, and its separator is precisely the minimum
cut closest to $B$.
\end{lemma}

\begin{proof}
Both $(P\cup L,Q\cap R)$ and $(P\cap L,Q\cup R)$ are valid.
The sum of their four side sizes is unchanged, so both are optimal.
Minimality of $|Q|$ forces $Q\cap R=Q$ and hence $P\cup L=P$.
This proves the inclusions and uniqueness. Applying them to the
separation constructed from $D$ gives the asserted description of $Q$.

To identify the cut, let $C$ cut $D$ from $B$ and let $(L,R)$ be a
corresponding separation for $D,B$. Then $(P\cup L,Q\cap R)$ is a
separation for $A,B$ whose separator is contained in $C$.
Indeed any vertex outside $C$ is in $L$ or $R$, and
$R\cap D=\varnothing$ puts every vertex of $R$ in $P$ or $Q$.
If $|C|\le |D|$, the new separation is optimal. Its target side
must equal $Q$, so its source side equals $P$ as well.
Thus $D\subseteq C$ and $D=C$. Deleting $D$ itself cuts $D$ from $B$.

Conversely, let $D'$ be any minimum $A$--$B$ cut and let $(L,R)$
be a separation for this cut. Since $Q\subseteq R$, no vertex of
$D'$ belongs to $Q$. Deleting $D$ therefore cuts $D'$ from $B$.
If $D'$ is the unique minimum $D'$--$B$ cut, $|D|=|D'|$ forces $D=D'$.
\end{proof}

We call this separation \emph{closest}. The direction in the definition
of a closest cut agrees with the closest-set convention applied from
$B$ in the reverse graph \cite[\S3.2]{kw}, \cite[Definition~13]{hlw}.
The sides above use the entire graph.

\subsection{Moving a set of vertices}

Use two patterns of allowed matrix positions, each indexed by $V$
in both dimensions. In the \emph{forward} pattern, row $i$ can match
column $j$ if $i=j$ or $i\to j$. In the \emph{reverse} pattern the rule
is $i=j$ or $j\to i$. Matching a column set into a row set always
means choosing distinct allowed rows.

\begin{lemma}[Moving sets]\label{lem:hall}
Let $(P,Q)$ be optimal for $A,B$.
\begin{enumerate}
\item For $U\subseteq V\st(Q\cup A)$, at least $|U|$ forward
neighbors of the columns $U$ lie in $P$.
\item For $U\subseteq V\st(P\cup B)$, at least $|U|$ reverse
neighbors lie in $Q$. If the separation is closest and $U\ne\varnothing$,
there are strictly more than $|U|$ such neighbors.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case let $N$ be the vertices of $P$ in $U$ or with
an arc into $U$. The pair $(P\st N,Q\cup U)$ is valid. Removing
$N$ prevents both intersection and an arc from the new source side
into $U$. The side sizes change in sum by $|U|-|N|$, proving the
inequality.

In the second case let $N$ be the vertices of $Q$ in $U$ or receiving
an arc from $U$. Now $(P\cup U,Q\st N)$ is valid. The same count
gives the weak inequality. For nonempty $U$, equality would leave
the pair optimal while strictly shrinking $Q$.
\end{proof}

We use finite Hall matching in the following elementary form.
If every subset of the columns has at least as many neighbors as
its size, all columns can be matched. To see this, induct on the number
of columns, with the empty case immediate. If some nonempty proper
subset attains equality, match it first by induction. Delete its
neighbors. The condition for what remains follows by adjoining that
subset to any remaining test set. Otherwise match one column to any
neighbor and delete both. Every nonempty subset left had at least
one spare neighbor, and induction finishes the proof.

For an optimal separation with $A\subseteq S$, match
$V\st(Q\cup S)$ into $P$ by Lemma~\ref{lem:hall}, then use diagonal
rows on $Q\st S$. The resulting forward matching and its reverse
counterpart, for $B\subseteq T$, are
\begin{equation}\label{eq:matches}
  V\st S\longrightarrow P\cup(Q\st S),\qquad
  V\st T\longrightarrow Q\cup(P\st T).
\end{equation}
Both avoid every separator row.

\subsection{Reserving one successor}

For a vertex $x$ in an optimal separator we will need a successor
$r_x\in Q$, with $x\to r_x$, such that there is a reverse matching
\begin{equation}\label{eq:spare}
  V\st(P\cup T)\longrightarrow Q\st\{r_x\}.
\end{equation}
Call such a separation, together with its request and successor,
a \emph{witness} for $x$. There are two ways to obtain one.

\begin{lemma}\label{lem:witness}
Every $x\in Z$ has a witness. So does every $a$ in the set
\[
  U_*=\{a\in S\cap T:d_a\ge 1\}.
\]
\end{lemma}
\begin{proof}
For $x\in Z$, take a closest separation whose separator contains $x$.
Since $x\notin T$, strict Hall applied to $\{x\}$ gives a neighbor
$r_x\in Q$. It is a successor because $x\notin Q$. Every nonempty
subset of the columns in~\eqref{eq:spare} has a spare neighbor, so
deleting this row still permits the matching.

For $a\in U_*$ take the request $\{a\},T\st\{a\}$. There is a
walk, so deleting $a$ alone is optimal. Take a separation with this
separator. Ordinary reverse Hall matches
$V\st(P\cup(T\st\{a\}))$ into $Q$. Column $a$ is present and
its matched row is a successor in $Q$. Discard that column, leaving
the row free for~\eqref{eq:spare}. This separation need only be optimal.
\end{proof}

\section{Two common matrices}\label{sec:matrices}

We prove a bound for any set $I\subseteq V$ of distinct vertices with
witnesses. Fix one witness $(P_x,Q_x,D_x,r_x)$ for each $x\in I$.
The requests may differ. We seek a matrix indexed by $I\times I$
with full rank but few generating columns. All scalars below are
rational.

\subsection{Choosing entries and prescribing one coefficient}

\begin{lemma}[Simultaneous choice]\label{lem:generic}
In either pattern, prescribe a nonempty open interval with rational
endpoints at each allowed position. There is a matrix $M$ with its
allowed entries in those intervals, zeros elsewhere, and every square
submatrix admitting an allowed perfect matching invertible.
\end{lemma}
\begin{proof}
Give each allowed position its own variable. Each required determinant
is a nonzero polynomial. Setting its matched entries to one and all
other entries to zero gives a permutation matrix on the square.
This substitution tests the polynomial and need not respect the intervals.
The product of the finitely many determinants is nonzero. A nonzero
polynomial cannot vanish on a product of infinite subsets of $\Q$.
Indeed, by induction on the number of variables make a nonzero
coefficient in the last variable nonzero, then avoid the finitely many
roots in that variable. Apply this to the rational points of our intervals.
\end{proof}

All principal blocks, including $M$ itself, are invertible by the
diagonal matching. We shall use two consequences.

\begin{lemma}[Prescribed entry and inverse support]\label{lem:pin}
Suppose $M$ has the property of Lemma~\ref{lem:generic}.
\begin{enumerate}
\item Let $K$ be the image of a matching of columns $J$ to rows.
For $z\notin K$ there is a row $p$ supported on $K\cup\{z\}$
such that $p(z)=1$ and $(pM)|_J=0$.
\item In the forward pattern $M^{-1}_{ij}=0$ unless $i\reach j$.
In the reverse pattern $M^{-1}_{ij}=0$ unless $j\reach i$.
\end{enumerate}
\end{lemma}
\begin{proof}
The square $M[K,J]$ is invertible. Express $M[z,J]$ as a linear
combination of its rows. Subtract the vector of coefficients, extended
by zero, from the unit row at $z$.

For the second part, first use the forward pattern. Put $p=e_iM^{-1}$,
where $e_i$ denotes the $i$th unit row. Let $F$ consist of the
vertices reachable from $i$ and let $N=V\st F$. We have
$M[F,N]=0$ since no arc leaves $F$. Restrict $pM=e_i$ to $N$ to
get $p|_N\,M[N,N]=0$. Invertibility gives $p|_N=0$.
Reverse the graph for the other pattern.
\end{proof}

For a boundary $U\subseteq V$ write
\[
 \w(M,U)=\{p\in\Q^V:\supp(pM)\subseteq U\}.
\]
Its elements are rows. By multiplying by $M^{-1}$ we have
\begin{equation}\label{eq:expand}
 p=\sum_{i\in U}(pM)_i\,e_iM^{-1}
 \qquad (p\in\w(M,U)).
\end{equation}

\subsection{A common null direction for the reverse evaluations}

Choose a single reverse matrix $R$ by Lemma~\ref{lem:generic}.
For each $x$, use~\eqref{eq:spare} in Lemma~\ref{lem:pin} with
$z=r_x$. This gives a row $p_x$ supported in $Q_x$ with
$p_x(r_x)=1$. Moreover $p_x\in\w(R,T)$. The matched columns give
the equations off $P_x\cup T$. For columns in $P_x$, the block
$R[Q_x,P_x]$ is zero by separation.

Choose one more row $q\in\w(R,T)$ satisfying
\begin{equation}\label{eq:q}
 q(y)\ne 0\quad(y\in I),\qquad (qR)_b\ne 0\quad(b\in T).
\end{equation}
To see that each first condition is possible individually, use
the reverse matching of~\eqref{eq:matches} for $y$, leaving row $y$
unused, and apply Lemma~\ref{lem:pin} at $y$. For a condition of
the second kind take $e_bR^{-1}$. Thus each forbidden equality is
a proper linear hyperplane in $\w(R,T)$. Their union cannot cover
the space, by the nonzero polynomial argument of
Lemma~\ref{lem:generic} applied to the product of their linear forms
in any basis.

For each $y\in I$ define a linear functional on rows and its value on
the witness for $x$ by
\begin{equation}\label{eq:read}
 L_y(p)=p(r_y)-\frac{q(r_y)}{q(y)}\,p(y),
 \qquad g_x(y)=L_y(p_x).
\end{equation}
The successor belongs to the witness for the \emph{evaluation vertex}
$y$. It stays fixed as $x$ varies. We will use the following identities.
\begin{align}
 L_y(q)&=0,\qquad g_x(x)=1,\qquad
    g_x(y)=0 \quad\text{if } y\in I\cap P_x, \label{eq:zeros}\\
 L_y(e_bR^{-1})&=0 \quad\text{if }y\text{ cannot reach }b .
 \label{eq:offpath}
\end{align}
The first equality follows from the definition. At $x$, the correction
term vanishes since $x\notin Q_x$. If $y\in P_x$, then $r_y\notin Q_x$
because $y\to r_y$, so both terms vanish. Finally, if $y$ cannot
reach $b$, neither can $r_y$. Apply Lemma~\ref{lem:pin} to both inverse
entries. The equation $L_y(q)=0$ will let us remove a different target
in each source block of the rank calculation.

\subsection{Small forward entries on the target side}

Suppose $I\ne\varnothing$, put $n=|V|$, and choose $M\ge 1$ bounding all
$|g_x(y)|$. Choose rational $\epsilon,\delta$ with
\begin{equation}\label{eq:scale}
 0<\epsilon<1,\qquad |I|\epsilon M<1,\qquad 0<n\delta<\epsilon .
\end{equation}
Only now choose a single forward matrix $C$ by
Lemma~\ref{lem:generic}, with diagonals in $(1,2)$ and allowed
off-diagonals in $(0,\delta)$.

\begin{lemma}\label{lem:small}
For every $x\in I$ there is an $h_x\in\w(C,S)$ equal to one at $x$,
zero on $D_x\st\{x\}$, and of absolute value at most $\epsilon$
on $Q_x$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pin} at $x$ with the forward matching
of~\eqref{eq:matches}. This gives all the assertions except the
estimate, and also gives zero on $Q_x\cap S$. Let
$H=\max_{i\notin P_x}|h_x(i)|$, which is at least one.
For $j\in Q_x\st S$ the equation $(h_x C)_j=0$ receives no
contribution from $P_x$. Therefore
\[
 |h_x(j)|\le |h_x(j)C_{jj}|
 \le \sum_{\substack{i\notin P_x\\i\ne j}}|h_x(i) C_{ij}|
 \le n\delta H<\epsilon H .
\]
Thus the maximum occurs on $D_x$ and equals one. No estimate on $P_x$
is needed.
\end{proof}

\section{The dimension bound}\label{sec:rank}

\begin{proposition}\label{prop:rank}
If each vertex of $I$ has a witness, then
\[
 |I|\le \sum_{a\in S}(|T_a|-1)_+ .
\]
\end{proposition}
\begin{proof}
There is nothing to prove for $I=\varnothing$. Otherwise form the square
matrix $W$ on $I$ with column $x$ given by
\[
 W_{yx}=h_x(y)g_x(y).
\]
The diagonal entries are one. For the remaining entries we have
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Position of $y\ne x$ & $|h_x(y)|$ & $|g_x(y)|$ & $|W_{yx}|$\\
\midrule
$P_x$ & unrestricted & $0$ & $0$\\
$D_x\st\{x\}$ & $0$ & $\le M$ & $0$\\
$Q_x$ & $\le\epsilon$ & $\le M$ & $\le\epsilon M$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
By~\eqref{eq:scale}, $W$ has full rank. Indeed, if $vW=0$ and
$|v_j|=\max_{y\in I}|v_y|>0$, the equation in column $j$ gives
$|v_j|\le |I|\epsilon M|v_j|<|v_j|$.

To bound the rank from above, use the fixed vectors
\[
 f_{ab}(y)=(C^{-1})_{ay}\,L_y(e_bR^{-1})
 \qquad (a\in S,\ b\in T,\ y\in I).
\]
Equation~\eqref{eq:expand} applied twice gives
\begin{equation}\label{eq:product}
 W_{\cdot x}=\sum_{a\in S}(h_xC)_a
                 \sum_{b\in T}(p_xR)_b\, f_{ab}.
\end{equation}
If $f_{ab}(y)\ne0$, then $a\reach y$ by Lemma~\ref{lem:pin}
and $y\reach b$ by~\eqref{eq:offpath}. Therefore $f_{ab}=0$
unless $b\in T_a$. For each fixed $a$ there is also the relation
\begin{equation}\label{eq:dependency}
 \sum_{b\in T_a}(qR)_b\,f_{ab}(y)
  =(C^{-1})_{ay}\,L_y(q)=0\qquad(y\in I).
\end{equation}
All its coefficients are nonzero by~\eqref{eq:q}. When $T_a$ is
nonempty one vector may thus be discarded. Equivalently, for any
$b_a\in T_a$, replace $p_x$ inside the $a$th block of~\eqref{eq:product}
by
\[
 p_x-\frac{(p_xR)_{b_a}}{(qR)_{b_a}}\,q.
\]
This leaves every reading unchanged and sets the coefficient of
$f_{a b_a}$ to zero. Support in $Q_x$ is no longer needed.
An empty $T_a$ contributes nothing. Counting the remaining vectors
proves the rank bound.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{thm:exact}]
Apply Proposition~\ref{prop:rank} with $I=Z\cup U_*$, using
Lemma~\ref{lem:witness}. The union is disjoint because $Z$ avoids $T$.
For $a\notin T$ one has $|T_a|=d_a$. For $a\in S\cap T$ one has
$|T_a|=d_a+1$ by the zero-step walk. In the latter case the difference
between $(|T_a|-1)_+$ and $(d_a-1)_+$ equals one exactly when $d_a\ge1$.
Consequently
\[
 |Z|+|U_*|\le \sum_{a\in S}(|T_a|-1)_+
       =\bb_G(S,T)+|U_*|.
\]
Cancel $|U_*|$.
\end{proof}

\section{What the torso preserves}\label{sec:torso}

\begin{lemma}\label{lem:torso}
For any $X\subseteq V$, $C\subseteq X$ and $u,v\in X\st C$, we have
\[
 u\reach v\text{ in }G-C
 \quad\Longleftrightarrow\quad
 u\reach v\text{ in }\Tor_G(X)-C.
\]
\end{lemma}
\begin{proof}
Record successive visits to $X$ on a surviving walk in $G$. A segment
between different consecutive recorded vertices is a torso arc. When
these vertices coincide, omit the excursion. This gives a surviving
torso walk, possibly of length zero. Conversely, expand each arc of a
surviving torso walk. Its internal vertices are outside $X$ and hence
outside $C$. If the walk has no arcs, its single vertex survives in
both graphs.
\end{proof}

\begin{proof}[Proof of the preservation assertions in Theorem~\ref{thm:exact}]
Put $X=Y\cup Z$ and $H=\Tor_G(X)$. For each request, every cut in
$H$ lifts to a cut of the same size in $G$ by Lemma~\ref{lem:torso}.
The original closest cut $D$ lies in $X$ and remains a cut in $H$
by the other implication. This gives both inequalities for $\lambda$.

For recovery, the same lemma applies to the request $D,B$ since
$D\cup B\subseteq X$. Any $D$--$B$ cut in $H$ of size at most $|D|$
is one in $G$ and hence equals $D$. Thus $D$ is closest in $H$.
\end{proof}

One may also track the strict sides. Restricting a closest separation
to $X$ preserves validity, since a torso arc from $P$ to $Q$ would
expand to a walk avoiding $D$. Its restricted target side is contained
in every optimal torso target side. To see this, lift the competing
cut, take its surviving target-reaching set in $G$, and apply
Lemma~\ref{lem:extreme} followed by Lemma~\ref{lem:torso}.
This proves recovery without comparing how many vertices disappear
from different target sides.

\section{Attaining the bound at fixed reachability}\label{sec:sharp}

\begin{proof}[Proof of the final assertion of Theorem~\ref{thm:exact}]
Use a reference graph $G$ realizing the given relation on $S\times T$.
Construct a new graph with one vertex per label, using the same vertex
for both roles of a shared label. For each $a\in S$, order the
$d=d_a$ elements of $T_a\st\{a\}$ as $b_1,\ldots,b_d$. If $d=0$
add nothing. If $d=1$ add $a\to b_1$. Otherwise add the private chain
and its exits
\[
  a\to x_1\to\cdots\to x_{d-1}\to b_d,\qquad
  x_j\to b_j\quad(1\le j<d).
\]
The indices $x_j$ are local to $a$. There are no other arcs.
All prescribed pairs are reachable. Conversely, map each internal
vertex to the source that owns its chain. Every arc then maps to
a reachable pair in $G$, possibly a repeated vertex. Concatenation
proves that there are no new reachable pairs on $S\times T$.
With disjoint populations every exit is a sink, so the graph is acyclic.

\begin{center}
\begin{tikzpicture}[x=1.6cm,y=.95cm,
  arr/.style={-{Stealth[length=5pt,width=4pt]},semithick,ink},
  src/.style={draw=ink,thick,circle,minimum size=22pt,inner sep=1pt,fill=ink!6},
  nodev/.style={draw=black!65,circle,minimum size=22pt,inner sep=1pt},
  goal/.style={draw=sea,thick,rounded corners=2pt,minimum width=26pt,
    minimum height=20pt,fill=sea!7},
  other/.style={draw=black!55,rounded corners=2pt,minimum width=26pt,minimum height=20pt}]
\node[src] (a) at (0,0) {$a$};
\node[nodev] (x1) at (1,0) {$x_1$};
\node[nodev,draw=rust,very thick,fill=rust!9] (x2) at (2,0) {$x_2$};
\node[nodev] (x3) at (3,0) {$x_3$};
\node[nodev] (x4) at (4,0) {$x_4$};
\node[goal] (b5) at (5,0) {$b_5$};
\node[other] (b1) at (1,-1.32) {$b_1$};
\node[goal] (b2) at (2,-1.32) {$b_2$};
\node[other] (b3) at (3,-1.32) {$b_3$};
\node[other] (b4) at (4,-1.32) {$b_4$};
\draw[arr] (a)--(x1);
\draw[arr] (x1)--(x2);
\draw[arr] (x2)--(x3);
\draw[arr] (x3)--(x4);
\draw[arr] (x4)--(b5);
\foreach \i in {1,2,3,4}{\draw[arr] (x\i)--(b\i);}
\end{tikzpicture}

\medskip
\small\parbox{.86\linewidth}{\textbf{Figure 1.} A single chain with five exits.
To select $x_2$ request $b_2$ and $b_5$ from $a$. Any unused shared
labels, including $b_1$ if it is also a source, are put in both
endpoint sets. Arcs of other chains are omitted.}
\end{center}

\noindent Fix an internal vertex $x_j$ of this chain. Set
\[
 F=(S\cap T)\st\{a,b_j,b_d\},\qquad
 A=F\cup\{a\},\qquad B=F\cup\{b_j,b_d\}.
\]
Every cut contains $F$. In the graph with $F$ deleted, any earlier
exit leads to a sink if it survives. Hence $F\cup\{x_j\}$ is a cut.
The direct chain to $b_d$ avoids both $F$ and $b_j$, so the optimum is
$|F|+1$ and no minimum cut deletes $b_j$.

The closest target side is contained in that for the optimum deleting
$F\cup\{x_j\}$, by Lemma~\ref{lem:extreme}. In particular it excludes
$x_j$. If $x_j$ survived the closest cut, its arc to the surviving $b_j$
would put it on that side. Thus the closest cut is exactly
$F\cup\{x_j\}$. All $\sum_a(d_a-1)_+$ distinct internal vertices
are forced into the union, as claimed.
\end{proof}

In fact, for \emph{every} relation the torso on the terminal labels
alone preserves all values of this example. Given a cut, replace each
deleted internal vertex by the source of its chain and discard any
isolated nonterminal labels. The size can only decrease or stay the same. A walk
from a terminal that visits a chain vertex must first have visited
its source. Thus a walk surviving the replacement would also have
survived the original cut. Apply Lemma~\ref{lem:torso} to a minimum cut.
The example separates the two requirements even when every source
reaches every target.

\section{Lower bounds when only values matter}\label{sec:lower}

Here the output may be any unweighted digraph containing the labels.
Only the cut values must agree. He, Li and Wahlstr\"om~\cite[\S4]{hlw}
credit the grid to Kratsch and Wahlstr\"om, who used it for cut covers
in their \href{https://arxiv.org/pdf/1111.2195v2#page=11}{preprint (p.~11)}.

\begin{proposition}[He, Li and Wahlstr\"om~{\cite[Lemma~21]{hlw}}]\label{prop:dag}
For $m\ge 2$ there is a directed acyclic graph with $2m$ sources and
$2m$ disjoint targets for which every vertex cut sparsifier has at
least $m^2$ vertices.
\end{proposition}
\begin{proof}
Group the sources into pairs $A_i$ and the targets into pairs $B_j$,
with $1\le i,j\le m$. For each cell $(i,j)$ add a private vertex
$c_{ij}$, arcs from both members of $A_i$ to $c_{ij}$ and arcs from
$c_{ij}$ to both members of $B_j$. These are all the arcs.
The request $A_i,B_j$ has value one. In the output choose a singleton
cut $\{p_{ij}\}$ for each such request.

For any two rows and two columns the request from those row groups to
those column groups has value four. Route one path per cell through
its center, using a different start in each row and a different end
in each column. These four paths are vertex-disjoint and the four
sources form a cut. The union of the four singleton cuts in the output
cuts the whole rectangle, so all four chosen vertices are distinct.
Any two cells lie in such a rectangle.
\end{proof}

We next use a single set of labels in both roles. This permits us to
specify a set of terminals $F$ that must be deleted before a request.
Indeed
\begin{equation}\label{eq:force}
 \lambda_G(A\cup F,B\cup F)
   = |F|+\lambda_{G-F}(A\st F,B\st F).
\end{equation}
The zero-step walks force all of $F$, and the remaining deletions
must cut exactly the surviving request. The identity also holds in
any output preserving all values. For general populations it applies
whenever the augmented request is allowed, in particular for
$F\subseteq S\cap T$.

Consequently the same set $X$ in Theorem~\ref{thm:main}, with
$S=T=Y$, works after \emph{any} terminal deletions. For every
partition $Y=A\sqcup B\sqcup F\sqcup U$, it contains a minimum
$A$--$B$ cut in $G-F$. Take a retained optimum for $A\cup F,B\cup F$
and remove $F$ from it. The same remaining cut is optimal in the
torso with $F$ deleted. This gives a quadratic existence bound in
the partition formulation of \cite[Corollary~1]{kw}, whose randomized
polynomial-time construction gives a cubic bound.

\newpage
\begin{theorem}[A common set of terminals]\label{thm:lower}
For every $m\ge 1$ there is a digraph on $m^2+m$ vertices with $2m$
common terminals such that every vertex cut sparsifier has at least
$m^2+m$ vertices.
\end{theorem}
\begin{proof}
Partition the $2m$ labels into $m$ groups $U_i$ of two. For each
ordered pair $i\ne j$ add just one nonterminal $c_{ij}$, with arcs
from both labels of $U_i$ into $c_{ij}$ and from $c_{ij}$ to both
labels of $U_j$. There are no diagonal cells. The input has
$2m+m(m-1)$ vertices. Let $H$ be any output preserving all values.
Call a path \emph{direct between labels} if it has no terminal in
its interior. By~\eqref{eq:force}, existence of such a path between
distinct labels is preserved. Delete every other label and test
whether the remaining value is positive.

For $i\ne j$, predelete all labels outside $U_i\cup U_j$. The
remaining value from $U_i$ to $U_j$ is one, since in the input a
walk must cross at $c_{ij}$. Choose one vertex $p_{ij}$ of the
surviving output whose deletion separates these groups.
It meets every direct path from either label of $U_i$ to either
label of $U_j$. All four choices of endpoints admit such paths.
Hence $p_{ij}$ is a nonterminal, since one can avoid any specified
label by choosing the endpoints appropriately.

It remains to prove that all these nonterminals are distinct. First
take nonempty disjoint sets of group indices $I,J$, each of size at
most two. Predelete all labels outside these groups. The input
admits $|I||J|$ vertex-disjoint paths from the groups of $I$ to
those of $J$, using the same choice of distinct endpoints as in
Proposition~\ref{prop:dag}. In the surviving output every path
between the two sides has a segment from a last label on the first
side to a first subsequent label on the second, with no other label
inside. Thus $\{p_{ij}:i\in I,j\in J\}$ is a cut. The lower bound
on its size forces distinctness throughout this rectangle.

Now consider cells $(i,j)$ and $(j,\ell)$, allowing $\ell=i$.
If their chosen vertex were the same $p$, take a direct path from the
first label of $U_j$ to a label of $U_\ell$ and one from a label of
$U_i$ to the second label of $U_j$. Follow the first up to $p$ and
the second from $p$ onward. This walk connects the two labels of
$U_j$ without any other terminal. Removing repetitions gives a direct
path, impossible in the input because there is no diagonal cell.

\begin{center}
\begin{tikzpicture}[x=1.7cm,y=.95cm,
 seg/.style={-{Stealth[length=5pt,width=4pt]},line width=.8pt,ink},
 bit/.style={draw=ink,rounded corners=2pt,minimum width=36pt,minimum height=20pt,fill=ink!6},
 hit/.style={draw=rust,thick,rounded corners=2pt,minimum width=36pt,minimum height=20pt,
   fill=rust!7}]
\node[bit] (i) at (-2,.62) {$u_i$};
\node[hit] (s) at (-2,-.62) {$u_j^0$};
\node[draw=rust,thick,circle,minimum size=22pt,fill=rust!7] (p) at (0,0) {$p$};
\node[hit] (t) at (2,.62) {$u_j^1$};
\node[bit] (l) at (2,-.62) {$u_{\ell}$};
\draw[seg] (i)--(p);
\draw[seg] (p)--(l);
\draw[seg,rust,very thick] (s)--(p);
\draw[seg,rust,very thick] (p)--(t);
\end{tikzpicture}

\medskip
\small\parbox{.87\linewidth}{\textbf{Figure 2.} If two cells meeting at group
$j$ share a cut vertex $p$, the lower left and upper right segments
join its distinct labels $u_j^0,u_j^1$. Arrows denote path segments
with no internal terminals.}
\end{center}
\noindent Every two distinct cells either fit in the first case or meet in this
way in some order. This proves the claimed count.
\end{proof}

At even $k$ the value-only problem therefore has a lower bound of
$k^2/4+k/2$ vertices and an upper bound of $k(k-1)$. The exact
worst-case value-only size is left open.

\newpage
\section{Formal verification and scope}\label{sec:formal}

The \href{https://github.com/MajesticMug/vertex-cut-sparsifiers-lean/tree/v1.0.0}{companion Lean 4 library}
takes a binary relation on a finite vertex
type and two finite sets. No order on the vertices or disjointness of
the sets is assumed. The torso has the retained subtype as its vertex
type. The main declaration, \code{Paper11.quadratic\_vertex\_cuts},
quantifies the retained set before the requests. Its conclusions include
the bound~\eqref{eq:budget}, a retained minimum deletion, equality of
values, and recovery of the original closest separator. The separate
audit rephrases a cut using reflexive transitive closure on the
subtype of survivors, and checks minimization against every deletion
in the two graphs.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration in \code{Paper11}\\
\midrule
Theorem~\ref{thm:main} for every $k$ & \code{directed\_sparsifier}\\
Closest-cut convention & \code{closest\_cut\_iff}\\
Dimension bound & \code{count\_witnesses}\\
Union outside $T$ & \code{closestUnion\_reach}\\
Preservation after any retained deletion & \code{reaches\_torso\_iff}\\
Sharpness and the terminal-only example & \code{sharp\_for\_reachability}\\
A minimum cut after terminal deletions & \code{terminal\_failures}\\
Better orientation for values & \code{value\_only}\\
DAG and common-terminal lower bounds & \code{value\_lower}, \code{common\_value\_lower}\\
\bottomrule
\end{tabular}
\end{center}

The proofs use Lean 4.33.0 and Mathlib. The audit permits only
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
It checks the mathematical declarations. It cannot certify the
historical comparison or establish priority. The claims concern
existence and vertex counts in the deletable-terminal model.

This paper is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The \href{https://github.com/MajesticMug/vertex-cut-sparsifiers-lean/releases/tag/v1.0.0}{versioned release}
includes the \href{https://github.com/MajesticMug/vertex-cut-sparsifiers-lean/blob/v1.0.0/LICENSE}{MIT-licensed code}
and instructions for verifying the proof.

\end{document}